\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\input{glyphtounicode}\pdfgentounicode=1
\hypersetup{pdftitle={Height and chain signs from P-partition support},pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 1, 1 November 2026; candidate results}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{example}{Example}
\newtheorem*{remark}{Remark}
\newcommand{\Des}{\operatorname{Des}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgnword}{\operatorname{sgn}}
\newcommand{\LE}{\mathcal L}
\newcommand{\cw}{\mathcal C}
\newcommand{\subseq}{\preccurlyeq}
\PaperTitle{Height and chain signs from $P$-partition support}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{1 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
For finite posets with arbitrary bijective labelings, we give a proof that
containment of the fundamental supports of their $P$-partition enumerators
forces reverse monotonicity of height. This answers a question of Lesnevich
and McNamara and implies that equality of the enumerators preserves height,
as asked by McNamara and Ward. The proof orders antichain levels against the
successive label comparisons of a longer chain. We also characterize the
binary sign subsequences occurring in every linear extension: they are
exactly those occurring along saturated chains. The constructive converse
produces an avoiding extension whenever no chain contains the prescribed
subsequence. The resulting support invariant recovers height and both
strict- and weak-edge maxima, and is strictly finer than these three numbers.
\end{abstract}
\PaperAssuranceStatus{The height and chain-sign results are provisional
candidate results, supported by the complete combinatorial arguments below.
An outside AI reviewer examined the arguments in Revision 1 and found no
defect; the support records this revision's changes. Exact finite diagnostics
also pass, but do not verify the universal statements. No human mathematical
examination or formal verification is documented. The results have not
received the human or complete mechanical verification needed to treat them
as established.}

\section{Introduction}

The $P$-partition enumerator records the descent sets of the labeled linear
extensions of a poset. Which features of the underlying poset can be recovered
from these descent sets alone? Lesnevich and McNamara
\cite[Corollary 3.7 and Question 3.8]{LM} prove necessary conditions for
fundamental-support containment using the separate numbers of strict and weak
edges on chains, and ask whether the same inequality holds for the total
number of chain edges. Their corrected version records positive answers
through six elements and for skew-diagram labelings. Naturally and
reverse-naturally labeled cases already follow from the separate-edge
bounds \cite[Corollary 3.7]{LM}; the natural-label equality case is also
\cite[Corollary 4.3(b)]{MW}. The issue is unrestricted mixed labelings. Theorem~\ref{thm:height}
gives the inequality for arbitrary finite bijectively labeled posets. It also
answers the earlier equal-enumerator height question of McNamara and Ward
\cite[Question 4.4]{MW}, whose chain length counts vertices rather than
edges.

The idea is to partition the first poset into antichain levels. Each level
may be listed in either increasing or decreasing label order without
violating the poset. A chain in the second poset prescribes opposing
directions for these levels. Matching descent sets would then force too
many chain vertices into too few monotone blocks. The essential step is
the block-index induction in the proof of Theorem~\ref{thm:height}.

Section~\ref{sec:words} gives a stronger statement for every binary word.
Its converse ranks vertices by the longest prefix that can be matched along
a chain, then sorts equal-rank fibers to prevent a further match. This yields
an avoiding linear extension, and gives a second route to the height result. The associated chain-sign
language also recovers the separate strict- and weak-edge maxima from
\mbox{\cite[Corollary 3.7]{LM}} under fundamental-support containment, while retaining
information that these maxima and height together do not determine.

The ingredients have substantial prior context. The fundamental expansion
used below is classical, and sorting fibers in opposite label directions is
part of Stembridge's enriched $P$-partition framework
\cite[Lemma 2.1 and \S2.3]{Stembridge}. The two-letter hook case of the
chain-sign result is already contained in Liu and Weselcouch
\cite[Lemma 6.1 and the proof of Lemma 6.3]{LW}. The contribution presented
here is the general chain obstruction and resulting recovery of height from
fundamental support. The dated source assessment in the accompanying report
records the scope and limitations of this attribution and novelty check.

\section{Fundamental support and height}

Let $P$ be a finite poset of size $n$ with a bijective labeling
$\omega:P\longrightarrow[n]$. We write $x\lessdot_P y$ for a cover.
A \emph{linear-extension word} lists the labels in an order respecting $P$;
the set of these words is $\LE(P,\omega)$. For a word $w=w_1\cdots w_n$ with
distinct entries, set
\[
 \Des(w)=\{i\in[n-1]:w_i>w_{i+1}\},\qquad
 D(P,\omega)=\{\Des(w):w\in\LE(P,\omega)\}.
\]
The height $h(P)$ of a nonempty poset is the maximum number of edges in a
chain, or equivalently its maximum chain cardinality minus one. Set
$h(\varnothing)=-1$. Taking the maximum over maximal chains gives the same
value for nonempty posets.

A $(P,\omega)$-partition is a map $f:P\longrightarrow\mathbb Z_{>0}$ such that
$f(x)\le f(y)$ for $x<_P y$, with strict inequality when
$\omega(x)>\omega(y)$. Its enumerator is
\[
 K_{(P,\omega)}(\mathbf x)=\sum_f\prod_{v\in P}x_{f(v)}.
\]
For $n\ge1$ and $S\subseteq[n-1]$, use the fundamental quasisymmetric function
\[
 F_{n,S}(\mathbf x)=
 \sum_{\substack{i_1\le\cdots\le i_n\\j\in S\Rightarrow i_j<i_{j+1}}}
 x_{i_1}\cdots x_{i_n},\qquad i_1,\ldots,i_n\in\mathbb Z_{>0}.
\]
The classical Stanley--Gessel expansion, in the form
\cite[Theorem 2.5]{LM}, is
\begin{equation}\label{eq:fundamental}
 K_{(P,\omega)}=\sum_{w\in\LE(P,\omega)}F_{n,\Des(w)}.
\end{equation}
The functions $F_{n,S}$ are linearly independent, and the displayed
coefficients are nonnegative integers. Thus, in a fixed degree, fundamental-support containment is precisely containment of the sets $D$.
At size zero the empty extension and empty product give
$K_{\varnothing}=F_{0,\varnothing}=1$.

\begin{theorem}\label{thm:height}
Let $(P,\omega)$ and $(Q,\tau)$ be finite bijectively labeled posets of the
same size. If
\[
 \supp_F K_{(P,\omega)}\subseteq\supp_F K_{(Q,\tau)},
\]
then $h(P)\ge h(Q)$.
\end{theorem}

\begin{proof}
The equal-empty case is immediate. Suppose that the common size is positive,
and put $r=h(P)+1$. Assign each vertex $v\in P$ the level
\[
 a(v)=\max\{|C|:C\text{ is a chain in }P\text{ ending at }v\}.
\]
If $u<_P v$, then $a(u)<a(v)$. Consequently the fibers
$A_i=\{v:a(v)=i\}$, $1\le i\le r$, are antichains, and listing them in level
order respects every comparison in $P$. All these fibers are nonempty:
on a longest $r$-vertex chain, the successive levels are $1,\ldots,r$.

Assume for a contradiction that $h(Q)\ge r$. Choose a chain
$q_0<_Q q_1<_Q\cdots<_Q q_r$. For each $i=1,\ldots,r$, order the labels of
$A_i$ in the direction opposite to the comparison between
$\tau(q_{i-1})$ and $\tau(q_i)$. Concatenate the resulting words. Since each
$A_i$ is an antichain, this gives a linear extension $\pi$ of $(P,\omega)$.

By \eqref{eq:fundamental} and support containment, there is an extension
$\rho$ of $(Q,\tau)$ with $\Des(\rho)=\Des(\pi)$. Cut $\rho$ into consecutive
blocks of sizes $|A_1|,\ldots,|A_r|$. The cuts are imposed using these sizes;
they need not be recoverable uniquely from the descent set. Each block is
monotone in the same direction as the corresponding block of $\pi$, since
all its internal adjacent comparisons agree. Boundary comparisons are unused.

Let $t_i$ be the index of the block containing $q_i$. As $\rho$ respects the
chain, $1\le t_0\le\cdots\le t_r\le r$. We claim that $t_i\ge i+1$.
The base $t_0\ge1$ is immediate. If $t_{i-1}\ge i+1$, monotonicity gives
$t_i\ge i+1$. Otherwise the induction hypothesis gives $t_{i-1}=i$.
The equality $t_i=i$ would place $q_{i-1}$ and $q_i$ in block $i$, whose
label direction is opposite to their comparison. This is impossible, so
again $t_i\ge i+1$. The resulting inequality $t_r\ge r+1$ contradicts
$t_r\le r$.
\end{proof}

\begin{corollary}\label{cor:equality}
If two finite bijectively labeled posets have equal $P$-partition
enumerators, then their heights are equal. In fact, equality of fundamental
supports suffices.
\end{corollary}
\begin{proof}
The enumerators are nonzero and homogeneous, so equality forces equal sizes.
Apply Theorem~\ref{thm:height} in both directions. The same argument applies
to equal fundamental supports, with their degree included in the index.
\end{proof}

\section{Chain signs and unavoidable subsequences}\label{sec:words}

For a distinct-entry word $w$, let $\sgnword(w)$ be its binary adjacent-sign
word, with $0$ for an ascent and $1$ for a descent. This is exactly the same
information as $\Des(w)$. Words of length zero or one have empty sign word.
A saturated chain means a cover path
$v_0\lessdot_P\cdots\lessdot_P v_m$; it need not be maximal. Its sign word is
$\sgnword(\omega(v_0)\cdots\omega(v_m))$. A one-vertex path has empty sign
word. Write $b\subseq c$ if $b$ is a subsequence of $c$, allowing gaps.

\begin{theorem}\label{thm:words}
Let $(P,\omega)$ be a finite bijectively labeled poset and let $b$ be a
nonempty binary word. Some saturated chain in $P$ has a sign word containing
$b$ as a subsequence if and only if
\[
 b\subseq\sgnword(w)\quad\text{for every }w\in\LE(P,\omega).
\]
If no such chain exists, the proof below constructs an extension avoiding $b$.
\end{theorem}

\begin{proof}
If $P$ is empty, its unique empty extension avoids every nonempty $b$,
and no chain contains $b$; both assertions are false. Assume henceforth
that $P$ is nonempty.

Suppose first that a saturated chain contains the required subsequence.
Select its corresponding cover edges. In any linear extension, the interval
of adjacent positions between the endpoints of a selected edge contains a
comparison with that edge's sign. Otherwise all adjacent comparisons in the
interval would have the opposite sign, forcing the opposite order of the
endpoint labels. The intervals for the selected edges are ordered and
disjoint as sets of adjacent positions, even if two edges share a vertex.
Selecting one matching sign from each therefore gives $b$ as a subsequence
of the extension's sign word.

For the converse, write $b=b_1\cdots b_k$ and assume that no saturated chain
contains $b$. Define the greedy prefix-matching transition, for $s\in\{0,1\}$
and $0\le i\le k$, by
\[
 \psi_s(i)=
 \begin{cases}
 i+1,&i<k\text{ and }s=b_{i+1},\\
 i,&\text{otherwise}.
 \end{cases}
\]
In particular $\psi_s(k)=k$. At a state $i<k$, one additional sign raises
the longest match length by at most one, and does so precisely when that
sign is $b_{i+1}$; state $k$ remains absorbing. Induction therefore shows that these greedy transitions
compute the longest prefix of $b$ occurring as a subsequence. Each $\psi_s$ is
nondecreasing: its value at $i$ is at most $i+1$, whereas its value at
$i+1$ is at least $i+1$.

For $v\in P$, let $r(v)$ be the largest prefix length of $b$ matched along
a saturated chain ending at $v$. The singleton path supplies length zero.
The ranks can be computed in a topological order by
\begin{equation}\label{eq:rank}
 r(v)=\max\bigl(\{0\}\cup
 \{\psi_{s(u,v)}(r(u)):u\lessdot_P v\}\bigr),
\end{equation}
where $s(u,v)$ is the sign of the cover. Indeed, every nontrivial path ends
with such a cover. Since $\psi_s$ is nondecreasing, it commutes with taking
the maximum of the possible predecessor match lengths. Thus the recurrence
computes a maximum attained on one path, rather than combining incompatible
partial matches from different paths.

By the avoidance assumption, $0\le r(v)<k$. Also $r(u)\le r(v)$ along
every cover and hence along every comparison. A cover with both endpoints
of rank $i$ must have sign opposite to $b_{i+1}$, since the other sign would
increase the rank in \eqref{eq:rank}. If two comparable vertices have the
same rank, every vertex on a saturated path between them also has that rank.
All labels on that path are therefore monotone in the direction opposite
to $b_{i+1}$.

List vertices by increasing rank, and within rank $i$ sort their labels in
the direction opposite to $b_{i+1}$. The preceding observations show that
the resulting word $w$ respects every comparison, so it is a linear
extension. Write $w=\omega(v_1)\cdots\omega(v_n)$, and let $t_j$ be the
greedy state after reading
$\sgnword(\omega(v_1)\cdots\omega(v_j))$, so $t_1=0$.
The crucial invariant is $t_j\le r(v_j)$. It holds initially. If the next
rank increases from $i=r(v_j)$ to $\ell=r(v_{j+1})>i$, a single comparison
increases the state by at most one, giving
$t_{j+1}\le i+1\le\ell$. Within rank $i$, if $t_j<i$ then one update
leaves $t_{j+1}\le i$; if $t_j=i$ then the next comparison has sign
opposite to $b_{i+1}$, so the state does not increase. This proves the
invariant. Since every rank is less than $k$, $t_n<k$ and $w$ avoids $b$.
\end{proof}

\begin{example}
Let $P$ have covers $2<_P1$ and $2<_P3$, with the displayed numbers as
labels, and take $b=01$. No chain has two edges. The ranks in
\eqref{eq:rank} are $r(2)=r(1)=0$ and $r(3)=1$. Sorting rank zero
decreasingly and rank one increasingly gives the extension $213$, whose
sign word $10$ avoids $01$. The other extension, $231$, has sign word
$01$: the theorem requires an avoiding extension, not avoidance by all
extensions when the chain obstruction is absent.
\end{example}

For a nonempty poset, let $\cw(P,\omega)$ consist of the empty word together
with all binary words that occur as subsequences of saturated-chain sign
words. The theorem identifies this set using descent support alone. Refining each
comparison of an arbitrary chain to a cover path preserves its sign as a
subsequence, since the endpoint label order forces a step of the same sign
on that segment. Thus arbitrary chains give the same language as saturated
chains. Extending cover paths to maximal chains also leaves the language
unchanged.

\begin{corollary}\label{cor:language}
If $D(P,\omega)\subseteq D(Q,\tau)$ for equally sized nonempty labeled
posets, then $\cw(Q,\tau)\subseteq\cw(P,\omega)$. Independently, every
nonempty labeled poset $(P,\omega)$ satisfies
\begin{equation}\label{eq:height-recovery}
 h(P)=\max\{|b|:b\subseq\sgnword(w)
                 \text{ for every }w\in\LE(P,\omega)\}.
\end{equation}
\end{corollary}
\begin{proof}
A nonempty $b\in\cw(Q,\tau)$ occurs in every $Q$-extension by
Theorem~\ref{thm:words}. Matching descent sets transfers this property to
every $P$-extension; the theorem then puts $b$ in $\cw(P,\omega)$. The
empty word is automatic. Every chain sign word has length at most $h(P)$,
and a longest chain has a sign word of length $h(P)$. For $h(P)>0$ the
theorem therefore gives \eqref{eq:height-recovery}; for $h(P)=0$ no
nonempty word is unavoidable, while the empty word is unavoidable.
\end{proof}

Taking the sign word of a longest chain in $Q$ in
Corollary~\ref{cor:language} recovers Theorem~\ref{thm:height}. Thus the two
proofs expose the same obstruction at different resolutions: total chain
length in the first, and a prescribed sequence of edge signs in the second.

\begin{remark}[Scalar consequences and strict refinement]
For $e\in\{0,1\}$ put
\[
 m_e(P,\omega)=\max\{j\ge0:e^j\in\cw(P,\omega)\}.
\]
These are respectively the maximum numbers of weak ($e=0$) and strict
($e=1$) edges on a chain. Corollary~\ref{cor:language} therefore gives
$m_e(P,\omega)\ge m_e(Q,\tau)$ for $e=0,1$ under fundamental-support
containment, recovering the $F$-support assertion of
\cite[Corollary 3.7]{LM}. Height and both edge-count maxima are thus scalar
consequences of one language inclusion; equal fundamental supports give
equal chain-sign languages. This argument does not establish the additional
$M$-support strict-edge assertion following that corollary.

The language strictly refines the triple $(h,m_1,m_0)$. Indeed, the chains
$1<_P3<_P2$ and $2<_Q1<_Q3$, with their displayed labels, both have triple
$(2,1,1)$, but their languages are respectively
$\{\varepsilon,0,1,01\}$ and $\{\varepsilon,0,1,10\}$, where
$\varepsilon$ denotes the empty word.
\end{remark}

\begin{remark}
The constant-word cases $b=0^j$ and $b=1^j$ recover the known jump-sequence
extrema \cite[Lemma 3.4, Corollaries 3.5 and 3.7]{LM}. The case $b=01$
corresponds to the familiar decreasing-then-increasing
hook extensions and is already present in \cite[\S6.1]{LW}. The statement
here permits an arbitrary binary word. It concerns subsequences, not
consecutive factors or exact chain words. For example, the chain
$1<_P4<_P2<_P3$, together with isolated labels $5,6$, has sign word $010$,
but its extension $154263$ has sign word $01101$. This contains $010$
as a subsequence and not as a consecutive factor.
\end{remark}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The results concern arbitrary finite posets with distinct labels and
fundamental-support containment in a fixed degree. Distinct real labels
may be standardized. Repeated labels, coefficient inequalities and
poset reconstruction are separate questions. The chain-sign language
records subsequences; no exact chain matching or consecutive-factor
conclusion is asserted. The constructive avoiding-extension criterion
provides more information than the height conclusion, and its further
uses are left open.

\paragraph{Research standard, status and verification.}
This work uses the author's own published research and verification protocol,
the \emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2 \cite{AIMR}. Theorems
\ref{thm:height} and~\ref{thm:words} and their corollaries have candidate
status. Their support is the written combinatorial proofs, together with
participating AI proof checks. The classical expansion
\eqref{eq:fundamental} is the sole imported mathematical identity used in
passing between enumerators and descent sets. The finite tests are
diagnostics, not a completeness argument for either theorem. No qualified
human or complete mechanical verification of the general arguments has
been recorded. The accompanying assurance record maps each claim to
its evidence and remaining assurance.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, computation,
source assessment, critical checking and exposition. Claude (Anthropic)
provided adversarial AI review of Revision 1. Robert Barritz directed
the target, scope and preparation and retains responsibility for release
and corrections. No human mathematical examination is documented. The
report distinguishes participating checks from fresh-context assessments
and from outside review; none is presented as human specialist examination.

\paragraph{Tools and computational resources.}
Python programs using exact integer and set operations provide small
controls and replay a fixed finite sample. They use no numerical
approximation and are not needed to follow the proofs. Offline diagnostic
replay requires ordinary Python, without a solver, accelerator, network
connection or external AI service. \LaTeX{} produces the article.

\paragraph{Reproducibility and supporting material.}\mbox{}\par
The accompanying \mbox{\small\texttt{PPARTITION\_HEIGHT\_SUPPORT\_V1.zip}}, version 1,
contains the exact article and source, an entry guide \nolinkurl{README.md},
the \emph{Verification and Reproducibility Report}, version 1
(\nolinkurl{VERIFICATION_REPORT.md}), and the claim-level assurance record
(\nolinkurl{ASSURANCE_RECORD.md}). These separate inspection of the
general proofs, quick illustrative controls and replay of the frozen finite
diagnostics. The source log records dated prior-art checks and their
coverage limits. File identities establish correspondence, not correctness.

\paragraph{Reuse and declarations.}
Original text and code are offered under CC0 1.0 Universal; cited works and
the imported catalogue retain their applicable rights, identified in the
support.

\paragraph{Corrections.}
Robert Barritz is responsible for corrections. Reports should identify the
edition and affected statement and may be submitted at
\url{https://tally.so/r/XxVr7O}. Released editions will be preserved, with
substantive corrections linked to the affected versions, following the
response process in \cite{AIMR}.

\end{document}